\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Monotone functions under association and under the lattice condition},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\lb}{\log_2}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\title{Monotone functions under association\\ and under the lattice condition}
\author{Reperta Laboratory \and Jehu Lara}
\date{25 December 2026\\[2pt]{\small Version 5.2}}
\begin{document}
\maketitle
\begin{abstract}
Fix the marginal probabilities of a random subset of $n$ elements and a monotone nonnegative set function. We compare the largest expected value over all laws with the largest one under two forms of positive dependence. Some associated law always achieves at least the fraction $1-(1-1/n)^n>1-1/e$, and this constant is best possible for each $n$. Under the stronger lattice condition of Fortuin, Kasteleyn and Ginibre, also called $\mathrm{MTP}_2$, no constant fraction survives. In a random graph on $k$ vertices with edge probabilities $2/k$, some vertex is joined to all others with probability one for a random star. Under the lattice condition this probability is at most $8/\sqrt k$, and its largest value is in fact $k^{-1+o(1)}$. For equal marginals this is the worst case up to the lower-order term: some law with the lattice condition then always keeps at least the fraction $1/(8\sqrt n)$, so the largest loss is $n^{1/2+o(1)}$. For arbitrary marginals the loss is at most $n^{2/3+o(1)}$, and at most $33\,n^{2/3}$ for increasing events. The first theorem with the weaker constant $1-1/e$, the bound $8/\sqrt k$ and the bound $1/(8\sqrt n)$ are verified in Lean.
\end{abstract}


\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, programs and text were produced by AI systems (Claude, Anthropic, and GPT-6.3 Astra, OpenAI) under the direction of the second author. \textbf{No person has checked the proofs line by line.} Theorem~\ref{assoc} with the constant $1-1/e$, the bound $8/\sqrt k$ of Theorem~\ref{lat} and part (a) of Theorem~\ref{upper} are verified in Lean. The constant for each $n$ in Theorem~\ref{assoc}, Theorem~\ref{graph} and parts (b) and (c) of Theorem~\ref{upper} are written proofs only. GPT-6.3 Astra also read the proofs in two earlier versions and found no false theorem. The errors of detail that it found are corrected here, and it has not seen the last corrections. None of this replaces a review by an expert.}}

\section{Results}
Identify subsets of $[n]$ with vectors in $\{0,1\}^n$. For $p\in[0,1]^n$ let $\F(p)$ be the set of laws of $X\in\{0,1\}^n$ with $\Pr[X_i=1]=p_i$ for all $i$. A law is \emph{associated} if $\operatorname{Cov}(g(X),h(X))\ge0$ for all increasing $g,h$ \cite{epw}. Let $\A(p)$ be the set of associated laws in $\F(p)$. Both sets are compact and contain the product law. For $f:2^{[n]}\to[0,\infty)$ that is monotone, meaning $f(S)\le f(T)$ for $S\subseteq T$, write $M(\mathcal C)=\max_{P\in\mathcal C}\E_Pf(X)$.

\begin{thm}\label{assoc}
Let $\alpha_n=1-(1-1/n)^n$. For every monotone $f\ge0$,
\[
 M(\A(p))\ \ge\ \alpha_n\,M(\F(p))\ >\ \Big(1-\frac1e\Big)M(\F(p))\qquad\text{if } M(\F(p))>0 .
\]
The constant $\alpha_n$ is best possible for each $n$.
\end{thm}

A law $P$ on subsets satisfies the \emph{lattice condition} if $P(S)P(T)\le P(S\cap T)P(S\cup T)$ for all $S,T$. This is the condition of Fortuin, Kasteleyn and Ginibre \cite{fkg}, also called $\mathrm{MTP}_2$. It implies association. Let $\mathcal L(p)$ be the set of these laws in $\F(p)$. It contains the product law and the law in which all elements use one common uniform variable.

\begin{thm}\label{lat}
Let $k\ge2$, let the ground set be the $\binom k2$ edges of the complete graph on $k$ vertices, let $p_e=2/k$ for every edge, and let $f(S)=1$ if some vertex is joined by $S$ to all others, and $f(S)=0$ otherwise. Then
\[
 M(\F(p))=1\qquad\text{and}\qquad M(\mathcal L(p))\ \le\ \frac8{\sqrt k}.
\]
Hence no positive constant can replace $\alpha_n$ in Theorem~\ref{assoc} if association is replaced by the lattice condition.
\end{thm}

The bound $8/\sqrt k$ has a short proof. The next theorem finds the right power of $k$. The lower bound is attained by the common uniform variable.

\begin{thm}\label{graph}
In the situation of Theorem~\ref{lat},
\[
 \frac2k\ \le\ M(\mathcal L(p))\ \le\ \frac{400\,\lb k}k\;2^{\sqrt{8\lb k}}\ =\ k^{-1+o(1)} .
\]
\end{thm}

How much can be lost in general? Let $\Lambda_n$ be the supremum of the ratios $M(\F(p))/M(\mathcal L(p))$ over all $p$ and all monotone $f\ge0$ on $n$ elements with $M(\F(p))>0$. Let $\Lambda_n^{=}$ be the same supremum when all $p_i$ are equal.

\begin{thm}\label{upper}
\begin{enumerate}
\item[(a)] $\Lambda_n^{=}\le8\sqrt n$.
\item[(b)] If $f$ is the indicator of an increasing event, then $M(\F(p))\le33\,n^{2/3}M(\mathcal L(p))$ for every $p$.
\item[(c)] $\Lambda_n\le99\,\lceil2+\frac13\lb n\rceil\,n^{2/3}$.
\end{enumerate}
\end{thm}
\begin{cor}\label{expo}
$\Lambda_n^{=}=n^{1/2+o(1)}$.
\end{cor}

\paragraph{Context.} Agrawal, Ding, Saberi and Ye introduced the correlation gap, which compares $M(\F(p))$ with the value of the product law \cite{adsy}. For monotone \emph{submodular} functions the product law keeps the fraction $1-1/e$ \cite{adsy,ccpv}. As it is associated, the bound $1-1/e$ is known in that case. For submodular $f$ the product law is in fact the best associated law, because association implies supermodular dependence \cite{cv}. Here is a direct argument. Let $Y$ be associated and let $\Delta(T)=f(T\cup\{1\})-f(T)$ for $T\subseteq[n]\setminus\{1\}$, which does not increase when $T$ grows. Then
\[
 \E f(Y)=\E f(Y\setminus1)+\E\,Y_1\Delta(Y\setminus1)\ \le\ \E f(Y\setminus1)+p_1\E\Delta(Y\setminus1),
\]
and the right side is the value after the first coordinate has been made independent of the others. The new law is again associated \cite{epw}, and we can repeat this with the other coordinates. Without submodularity the product law gives no positive fraction, see Section~\ref{sharp}. Theorem~\ref{assoc} says that association is enough to restore the same constant for all monotone functions. Theorem~\ref{lat} says that the lattice condition is too strong for that.

Ramachandra suggested studying the gap when positive correlations are allowed \cite{r}. If only the pairwise covariances must be nonnegative, or if the law must have positive upper orthant dependence, the two maxima differ by a factor of at most $4/3$ for all monotone functions, and $4/3$ is best possible. This was proved by Zhang \cite{z}, who also gives the exact constant for general lower bounds on the pair probabilities. Zhang points out that association is different, computes the obstruction $(1-1/n)^n$ used below, and notes that the submodular case follows from the earlier theorem. The following table collects the suprema of the ratios $M(\F(p))/M(\mathcal C)$ over all $n$, $p$ and $f$ with $M(\F(p))>0$.
\begin{center}
\renewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{4pt}
\begin{tabular}{lcc}
\toprule
Requirement on the law & Monotone $f$ & Monotone submodular $f$\\
\midrule
Nonnegative pairwise covariances & $4/3$ \cite{z} & $4/3$ \cite{z}\\
Positive upper orthant dependence & $4/3$ \cite{z} & $4/3$ \cite{z}\\
Association & $e/(e-1)$ (Theorem \ref{assoc}) & $e/(e-1)$ \cite{adsy,ccpv,z}\\
Lattice condition ($\mathrm{MTP}_2$) & unbounded (Theorems \ref{lat}--\ref{upper}) & $e/(e-1)$ \cite{adsy,ccpv,z}\\
Mutual independence & unbounded & $e/(e-1)$ \cite{adsy,ccpv}\\
\bottomrule
\end{tabular}
\end{center}

\section{Association: proof of Theorem \ref{assoc}}\label{union}
For $n=1$ every law is associated. Let $n\ge2$. The maximum over $\F(p)$ is a linear program with $n+1$ equality constraints. So some maximizer has at most $n+1$ distinct atoms $S_1,\ldots,S_N$, with weights $w_j>0$ and $\sum_jw_j=1$.

\emph{Construction.} Let $B_1,\ldots,B_N$ be independent events and let $Y'$ be the union of the sets $S_j$ for which $B_j$ occurs. If $N\le n$, take $\Pr[B_j]=w_j$. Then $i\notin Y'$ has probability $\prod_{j:\,i\in S_j}(1-w_j)\ge1-\sum_{j:\,i\in S_j}w_j=1-p_i$.

If $N=n+1$, some $S_l$ has no private element, that is, each of its elements lies in another $S_j$. Otherwise there would be $n+1$ different private elements. Let $u\le v$ be the two smallest weights and put
\[
 \rho(u,v)=\frac{1-u-v}{(1-u)(1-v)}=1-\frac u{1-u}\cdot\frac v{1-v}\ \in[0,1].
\]
Take $\Pr[B_j]=w_j$ for $j\ne l$ and $1-\Pr[B_l]=\rho(u,v)(1-w_l)$. An element $i\in S_l$ belongs to at least two of the sets. Let their weights include $u'\le v'$. As $\rho$ decreases in both arguments, $\rho(u,v)\ge\rho(u',v')$, and $i\notin Y'$ has probability at least $1-u'-v'$ times the product of $1-w_j$ over the other sets that contain $i$. This is again at least $1-p_i$.

In both cases no marginal of $Y'$ exceeds its target. Add each $i$ independently with the probability that raises its marginal to exactly $p_i$ (if the marginal is $q_i<1$, this probability is $(p_i-q_i)/(1-q_i)$), and call the result $Y$. Its indicators are increasing functions of independent random variables. So $Y$ is associated \cite{epw}, and its law belongs to $\A(p)$.

\emph{Value.} Fix $t>0$, let $J=\{j:f(S_j)\ge t\}$ and $s=\sum_{j\in J}w_j=\Pr[f(X)\ge t]$. If some $B_j$ with $j\in J$ occurs, then $f(Y)\ge t$. If $|J|\le n$, none of them occurs with probability at most $\prod_{j\in J}(1-w_j)\le(1-s/n)^n$, by the inequality of arithmetic and geometric means after adding factors equal to one. If $|J|=n+1$, then $s=1$ and the probability is $\rho(u,v)\prod_j(1-w_j)$. In this product $\rho(u,v)(1-u)(1-v)=1-u-v$, so it has $n$ factors with sum $n-1$, and it is at most $(1-1/n)^n$. Hence
\[
 \Pr[f(Y)\ge t]\ \ge\ 1-\Big(1-\frac sn\Big)^n\ \ge\ \alpha_n\,s ,
\]
because the middle expression is concave in $s\in[0,1]$. Integrating over $t$ gives $\E f(Y)\ge\alpha_n M(\F(p))$.

\emph{Sharpness.} Let $p_i=1/n$ and let $f$ indicate that the set is nonempty. A uniformly random singleton gives value $1$. For an associated law the indicators of the events $X_i=0$ are decreasing functions, and by induction $\Pr[X=0]\ge\prod_i(1-p_i)=(1-1/n)^n$. So $M(\A(p))\le\alpha_n$, and the product law attains this value.\hfill$\square$

\section{The lattice condition: proof of Theorem \ref{lat}}\label{latsec}
A star at a uniformly random vertex contains a given edge with probability $2/k$ and always has $f=1$. This gives the first claim.

Let $P\in\mathcal L(p)$ and write $p=2/k$ for the common edge probability. Call a vertex \emph{universal} in $S$ if $S$ joins it to all others, and let $N(S)$ be the number of universal vertices. A universal vertex uses $k-1$ edges and an edge has two ends, so
\begin{equation}
 N(S)\ \le\ \frac{2|S|}{k-1}.\label{count}
\end{equation}
For $r>0$ put $B(r)=\E\big[N;\ |S|\le r(k-1)\big]$. By (\ref{count}), $B(r)\le2r$.

\emph{One step between scales.} We show that
\begin{equation}
 B(r)^2\ \le\ 4pr\,B(2r).\label{step}
\end{equation}
Let $D_i$ be the event that $i$ is universal and $|S|\le r(k-1)$. Take vertices $i,j$, possibly equal, and an edge $e$ that contains both. If $S\in D_i$ and $T\in D_j$, then $e\in S\cap T$. In $S\cup T$ both $i$ and $j$ are universal, and $|S\cup T|\le2r(k-1)$. The four functions theorem \cite{ad} therefore gives
\[
 P(D_i)\,P(D_j)\ \le\ P(e\in S)\cdot P\big(i,j\text{ universal},\ |S|\le2r(k-1)\big).
\]
The first factor on the right is $p$. Summing over all $i$ and $j$ gives $B(r)^2\le p\,\E[N^2;\,|S|\le2r(k-1)]$. On this event $N\le4r$ by (\ref{count}), which proves (\ref{step}).

\emph{All scales.} Let $K=\sup_{r>0}B(r)/(pr)$. It is at most $2/p$, so it is finite. By (\ref{step}), $B(r)^2\le4pr\cdot K\cdot 2pr=8K(pr)^2$ for every $r$. Thus $K^2\le8K$, that is, $B(r)\le8pr$ for all $r$.

\emph{Conclusion.} The expected size of $S$ is $p\binom k2=k-1$. By Markov's inequality $P(|S|>r(k-1))\le1/r$, so
\[
 P(f=1)\ \le\ B(r)+\frac1r\ \le\ 8pr+\frac1r .
\]
With $r=(8p)^{-1/2}$ the right side is $2\sqrt{8p}=8/\sqrt k$.\hfill$\square$

\section{The right power: proof of Theorem \ref{graph}}\label{graphsec}
\emph{Lower bound.} Include all edges with probability $2/k$ and none otherwise.

\emph{Setup for the upper bound.} Let $P\in\mathcal L(p)$, $p=2/k$ and $L=\lb k\ge1$. For a set $W$ of at least two vertices let $S[W]$ be the set of edges of $S$ inside $W$. Call a vertex $i\in W$ universal in $W$ if $S$ joins it to all other vertices of $W$, and let $\theta(W)$ be the probability that some vertex of $W$ is universal in $W$. If $i$ is universal in $W$ and $i\in Y\subseteq W$ with $|Y|\ge2$, then $i$ is universal in $Y$. If a given vertex of $W$ is universal in $W$, then $S$ contains any fixed edge of $W$ at this vertex. So $\theta(W)\le p|W|$. We have to bound $\theta(V)$ for the set $V$ of all vertices.

Put $\eta=1/L\le1$ and choose $V'$ with $|V'|\ge2$ for which $\theta(V')\,|V'|^{-\eta}$ is largest. Let $m=|V'|$ and $\theta=\theta(V')$. Then
\begin{equation}
 \theta\ \ge\ (m/k)^\eta\,\theta(V)\ \ge\ \tfrac12\theta(V),\qquad \theta(Y)\le2^{-\eta}\theta\quad\text{if }Y\subseteq V',\ 2\le|Y|\le m/2 .\label{choice}
\end{equation}
Write $\theta=xp$, so $x\le m$. Let $J=\lceil\sqrt{8L}\,\rceil$. If $m<2^{J+2}$ then $x<2^{\sqrt{8L}+3}$ and $\theta(V)\le2xp<32\cdot2^{\sqrt{8L}}/k$, which is enough. From now on $m\ge2^{J+2}\ge32$.

\emph{Many vertices are universal with comparable probability.} Put $\sigma=2pm^2/(\eta\theta)$ and let $q_i$ be the probability that $i$ is universal in $V'$ and $|S[V']|\le\sigma$. Let $Y$ consist of the $\lfloor m/2\rfloor$ vertices of $V'$ with the largest $q_i$. If a vertex of $Y$ is universal in $V'$, it is universal in $Y$. So by (\ref{choice}), with probability at least $(1-2^{-\eta})\theta\ge\frac\eta2\theta$ there is a vertex of $V'\setminus Y$ that is universal in $V'$. The expected size of $S[V']$ is at most $pm^2/2$. By Markov's inequality $P(|S[V']|>\sigma)\le\frac\eta4\theta$. Hence $\sum_{i\in V'\setminus Y}q_i\ge\frac\eta4\theta$, and
\begin{equation}
 q_i\ \ge\ u:=\frac{\eta\theta}{4m}\qquad\text{for all }i\in Y.\label{many}
\end{equation}

\emph{Doubling.} For $A\subseteq Y$ with $|A|=a$ let $D_A$ be the event that all vertices of $A$ are universal in $V'$ and $|S[V']|\le a\sigma$. Let $A,B\subseteq Y$ be disjoint with $a$ elements each, and let $K_{A,B}$ be the event that $S$ contains all $a^2$ edges between $A$ and $B$ and $|S[V']|\le a\sigma$. If $S\in D_A$ and $T\in D_B$, then $S\cap T\in K_{A,B}$ and $S\cup T\in D_{A\cup B}$. The four functions theorem gives
\begin{equation}
 P(D_A)\,P(D_B)\ \le\ P(K_{A,B})\,P(D_{A\cup B}).\label{double}
\end{equation}
By (\ref{many}) and induction all $P(D_A)$ with $|A|$ a power of two are positive. Let $\ell_j$ be the mean of $\lb P(D_A)$ over all $A\subseteq Y$ with $2^j$ elements. Let $(A,B)$ be a uniformly random pair of disjoint subsets of $Y$ with $a=2^j$ elements each, and suppose $2^{j+2}\le|Y|$. Taking logarithms and means in (\ref{double}) and using Jensen's inequality,
\begin{equation}
 2\ell_j\ \le\ \lb\E_{A,B}P(K_{A,B})+\ell_{j+1}.\label{logs}
\end{equation}
Fix a graph on $V'$ with at most $a\sigma$ edges. If it contains all edges between $A$ and $B$, it contains the edges of every matching between $A$ and $B$. Generate $(A,B)$ from a uniformly random sequence of $2a$ distinct vertices of $Y$: group consecutive vertices into $a$ pairs, and put the first vertex of each pair in $A$ and the second in $B$. Given the earlier pairs, each pair is a uniformly random pair among at least $|Y|-2a+2\ge\frac m4+\frac32$ remaining vertices, so it is an edge of the graph with conditional probability at most $a\sigma/(m^2/32)$. With
\[
 \delta=\frac{32\sigma}{m^2}=\frac{64\,p}{\eta\theta}=\frac{64}{\eta x}
\]
we get $\E_{A,B}P(K_{A,B})\le(a\delta)^a$. For $h_j=2^{-j}\ell_j$ inequality (\ref{logs}) becomes $h_{j+1}\ge h_j-\frac12(j+\lb\delta)$. Since $h_0\ge\lb u$ and $2^{J+1}\le|Y|$,
\begin{equation}
 h_J\ \ge\ \lb u+\frac J2\lb\frac1\delta-\frac{J(J-1)}4 .\label{hlow}
\end{equation}

\emph{Comparison.} Let $a=2^J$. A fixed graph on $V'$ with at most $a\sigma$ edges has at most $2a\sigma/(m-1)$ universal vertices. A uniformly random set $A\subseteq Y$ with $a$ elements consists of such vertices with probability at most
\[
 \Big(\frac{2a\sigma}{(m-1)|Y|}\Big)^a\ \le\ \Big(\frac{16a\sigma}{m^2}\Big)^a\ \le\ (a\delta)^a .
\]
This bounds the mean of $P(D_A)$ over $A$. By Jensen's inequality $h_J\le J+\lb\delta$. Put $X=1/\delta=\eta x/64$. Then $\frac1u=\frac{4m}{\eta\theta}\le\frac{4k}{\eta xp}=\frac{k^2}{32X}$. Together with (\ref{hlow}),
\[
 \Big(2+\frac J2\Big)\lb X\ \le\ 2L+J+\frac{J(J-1)}4,\qquad\text{so}\qquad \lb X\ \le\ \frac{4L}{J+4}+\frac{J^2+3J}{2(J+4)}\ \le\ \sqrt{8L}+\frac12 .
\]
Therefore $\theta(V)\le2xp=\frac{4x}k=\frac{256LX}k\le\frac{400L}k2^{\sqrt{8L}}$.\hfill$\square$

\section{Laws that keep a power of \texorpdfstring{$n$}{n}: proof of Theorem \ref{upper}}\label{uppersec}
The laws are built from disjoint blocks. If disjoint sets are switched on independently, the resulting law satisfies the lattice condition, with equality for all pairs of sets in its support. Two operations preserve the condition. First, a law may be replaced by the empty set with some fixed probability. Secondly, an element may be added independently with some probability $\rho$. For the second one write $P'$ for the new law and let both $S$ and $T$ contain the new element $i$. In the product $P'(S)P'(T)$ put $\alpha=P(S)P(T\setminus i)$, $\beta=P(S\setminus i)P(T)$, $c=P((S\cap T)\setminus i)P(S\cup T)$ and $d=P(S\cap T)P((S\cup T)\setminus i)$. Then $\alpha,\beta\le c$ and $\alpha\beta\le cd$. From $(c-\alpha)(c-\beta)\ge0$ we get $c(\alpha+\beta)\le c^2+\alpha\beta\le c(c+d)$, hence $\alpha+\beta\le c+d$. For $c=0$ this is trivial. The other terms are immediate. This is a special case of a theorem of Karlin and Rinott \cite{kr}. So the marginals of a law with the lattice condition can be raised to any larger values, and monotone functions do not lose by it.

\emph{Proof of {\rm(a)}.} Let all marginals be $p$. If $p=0$, there is only one law, so let $p>0$. Let $P\in\F(p)$ be a law with at most $n+1$ atoms that attains $M(\F(p))$. It exists as in Section~\ref{union}. Scale $f$ to $\E_Pf=1$, and suppose that $M(\mathcal L(p))<1/(8\sqrt n)$. Some atom $S$ of $P$ satisfies $P(S)f(S)\ge1/(n+1)$. If $S=\emptyset$, then every law gives at least $f(\emptyset)\ge1/(n+1)$. Otherwise $p\ge P(S)$. Taking all elements with probability $p$ and none otherwise gives
\begin{equation}
 p\,f([n])\ \le\ M(\mathcal L(p)),\label{all}
\end{equation}
so $M(\mathcal L(p))\ge1/(n+1)$ in both cases. Hence $n+1>8\sqrt n$, that is, $n\ge62$.

By (\ref{all}) we have $f([n])<1/(8p\sqrt n)$. As $f([n])\ge1$, this gives $p\sqrt n<\frac18$. Let $x=\sqrt n/4$ and $M=\lfloor1/(p\sqrt n)\rfloor\ge8$. Draw $S_1,\dots,S_M$ independently from $P$. Call $S_j$ good if $|S_j|\le x$ and $S_j$ is disjoint from all the others. If $|S_j|\le x$, it meets another set with probability at most $(M-1)xp\le\frac14$. So the expected sum of $f(S_j)$ over the good sets is at least $\frac34MF$ with $F=\E_P[f;\,|S|\le x]$. Fix an outcome for which the sum is at least that large. Switch on the good sets independently with probability $p$ each, and add every other element independently with probability $p$. This law belongs to $\mathcal L(p)$. The probability that a given good set is on and all other good sets are off is at least $p(1-Mp)$. So
\[
 M(\mathcal L(p))\ \ge\ p\,(1-Mp)\cdot\tfrac34MF\ \ge\ \frac{0.58}{\sqrt n}\,F ,
\]
since $Mp\le1/\sqrt n$ and $M\ge\frac89\cdot\frac1{p\sqrt n}$. Hence $F<0.22$. On the other hand,
\[
 1-F=\E_P[f;\,|S|>x]\ \le\ f([n])\,P(|S|>x)\ <\ \frac1{8p\sqrt n}\cdot\frac{np}x=\frac12 .
\]
This is a contradiction.

\emph{Proof of {\rm(b)}.} Let $f$ be the indicator of the increasing event $\mathcal U$. Let $P\in\F(p)$ attain $\pi=M(\F(p))$. If $\pi=0$, there is nothing to prove, so let $\pi>0$. Let $P_1$ be the law $P$ conditioned on $\mathcal U$. Its marginals satisfy $r_i\le p_i/\pi$. Put $\alpha=n^{-2/3}$, let $H$ be the set of $i$ with $r_i\ge\alpha$ and let $C$ be its complement. Then $\sum_Cr_i^2\le n\alpha^2=n^{-1/3}$.

Draw $T_1,\dots,T_M$ independently from $P_1$ with $M=\lceil n^{1/3}/4\rceil$. Call $T_j$ good if $T_j\cap C$ contains no $i$ with $r_i<\frac1{4n}$ and is disjoint from the other sets $T_l\cap C$. Each of the two conditions fails with probability at most $\frac14$. So in some outcome there are at least $M/2$ good sets. Now define a law. With probability $\pi\alpha$, include all of $H$ and switch on the sets $T_j\cap C$ of the good $T_j$ independently with probability $\frac14n^{-1/3}$ each. Otherwise take the empty set. This law satisfies the lattice condition. An element of $H$ has marginal $\pi\alpha\le\pi r_i\le p_i$. An element of a good set $T_j\cap C$ has marginal $\frac{\pi}{4n}\le\pi r_i\le p_i$. So the marginals can be raised to $p$. If some set is switched on, the outcome contains the whole of some $T_j\in\mathcal U$. Hence
\[
 M(\mathcal L(p))\ \ge\ \pi\alpha\Big(1-\big(1-\tfrac14n^{-1/3}\big)^{M/2}\Big)\ \ge\ \pi\,n^{-2/3}\big(1-e^{-1/32}\big)\ \ge\ \frac{\pi}{33\,n^{2/3}} .
\]
\hfill$\square$

\emph{Proof of {\rm(c)}.} Let $P\in\F(p)$ attain $M(\F(p))$. For $j\ge1$ put $q_j=2^{-j}$ and let $t_j$ be the largest $t$ with $P(f\ge t)\ge q_j$. If $t>t_j$, then $P(f\ge t)<q_j$. Integrating $P(f\ge t)$ over $t$,
\begin{equation}
 M(\F(p))\ \le\ t_1+\sum_{j\ge1}q_j(t_{j+1}-t_j)\ =\ \sum_{j\ge1}q_jt_j .\label{layers}
\end{equation}
Let $\alpha=n^{-2/3}$ and $H_j=\{i:p_i\ge q_j\alpha\}$. We repeat the proof of (b) for the event $f\ge t_j$, whose probability is at least $q_j$. The marginals $r_i$ of $P$ conditioned on this event satisfy $r_i\le p_i/q_j$. So $r_i<\alpha$ outside $H_j$, and with $H_j$ in place of $H$ we again get $T_1,\dots,T_M$ of which at least $M/2$ are good. Let $Q_j$ be the law that includes $H_j$ and switches on the sets $T_l\setminus H_j$ of the good $T_l$ independently with probability $\frac14n^{-1/3}$ each. As before $\E_{Q_j}f\ge t_j/33$. An element of a good $T_l\setminus H_j$ has $p_i\ge q_jr_i\ge q_j/(4n)$. Hence every set in the support of $Q_j$ contains $H_j$ and is contained in $\{i:p_i\ge q_j/(4n)\}$.

Let $d=\lceil2+\frac13\lb n\rceil$, so $2^d\ge4n^{1/3}$. Choose a residue class $J$ modulo $d$ of positive integers for which $\sum_{j\in J}q_jt_j$ is largest. By (\ref{layers}) this sum is at least $M(\F(p))/d$. Let $Q$ be the law that is $Q_j$ with probability $\frac13q_j\alpha$ for each $j\in J$, and the empty set otherwise.

\emph{Lattice condition.} Each $Q_j$ satisfies it. Let $j<j'$ be in $J$. Then $q_{j'}\alpha\le2^{-d}q_j\alpha\le q_j/(4n)$, so every set in the support of $Q_j$ is contained in every set in the support of $Q_{j'}$. If $S$ and $T$ are incomparable, only products of $Q_j$ with itself contribute to $Q(S)Q(T)$, and their sum is at most $Q(S\cap T)Q(S\cup T)$. For comparable sets there is nothing to prove.

\emph{Marginals.} Fix $i$. The $j\in J$ with $i\in H_j$ satisfy $q_j\alpha\le p_i$, and consecutive elements of $J$ differ by $d\ge2$. So they contribute at most $\frac13p_i(1+\frac14+\frac1{16}+\cdots)=\frac49p_i$ to the marginal of $i$. The other $j$ that contribute satisfy $q_j/(4n)\le p_i<q_j\alpha$. As $4n\alpha\le2^d$, there is at most one of them in $J$, and it contributes at most $\frac13q_j\alpha\cdot\frac14n^{-1/3}=\frac13\cdot\frac{q_j}{4n}\le\frac13p_i$. So the marginals of $Q$ are at most $p$, and they can be raised to $p$.

\emph{Value.} $M(\mathcal L(p))\ge\sum_{j\in J}\frac13q_j\alpha\cdot\frac{t_j}{33}\ge\frac\alpha{99\,d}\,M(\F(p))$.\hfill$\square$

\begin{proof}[Proof of Corollary \ref{expo}]
The upper bound is Theorem \ref{upper}(a). For the lower bound take the largest $k$ with $\binom k2\le n$ and let $f$ ignore the other elements. Restricting a law with the lattice condition to a subset of the elements preserves the condition \cite{kr}. By Theorem \ref{graph} the ratio is at least $k^{1-o(1)}=n^{1/2-o(1)}$.
\end{proof}

\section{Remarks}\label{sharp}
\emph{What remains open.} For arbitrary marginals we only know $n^{1/2-o(1)}\le\Lambda_n\le n^{2/3+o(1)}$, and the same bounds for increasing events alone. For moderate $n$ the simple bound $\Lambda_n\le n+1$ is better than part (c) of Theorem \ref{upper}. It comes from one atom $S$ of an optimal law with $P(S)f(S)\ge M(\F(p))/(n+1)$ and the law with one common uniform variable, which contains $S$ with probability $\min_{i\in S}p_i\ge P(S)$ (with probability $1$ if $S=\emptyset$). In Theorem \ref{graph} we do not know whether the factor $2^{\sqrt{8\lb k}}$ is needed. The constants there are not optimized, and the bound is smaller than $8/\sqrt k$ only for $k$ beyond about $2^{71}$.

\emph{Supermodular functions.} For supermodular $f$ the law with one common uniform variable attains $M(\F(p))$. This is well known, and that law satisfies the lattice condition. For submodular $f$ the product law keeps $\alpha_n$. The loss in Theorem~\ref{lat} needs a function that is neither.

\emph{Existence, not every law.} The theorem says that some associated law does well. It does not say it of every associated law. Take $n$ elements with marginals $1/n$ and the indicator that the set is nonempty. If all elements are present or absent together, the law is associated and its value is only $1/n$.

\emph{Without submodularity, independence can lose everything.} Take the points of a projective plane of order $q$, where $q$ is a prime power, equal marginals $p=(q+1)/(q^2+q+1)$, and let $f$ indicate that some line is contained in the set. A uniformly random line gives value $1$. Under the product law the value is at most $(q^2+q+1)p^{q+1}$, which tends to $0$ as $q\to\infty$. By Theorem~\ref{assoc} some associated law keeps more than $1-1/e$.

\section{Tests and formal verification}
\emph{Numerical tests.} The construction of Section~\ref{union} was repeated in exact arithmetic in 1,500 random cases with two or three elements. All marginals were exact. The comparison of 196,975 pairs of increasing events and 22,958 level sets showed no failure. For Theorem~\ref{lat}, we drew 9,326 random laws with the lattice condition on the edges of graphs with three to five vertices, adjusted them to marginals $2/k$, and tested $P(D_i)P(D_j)\le p\,P(D_i\cap D_j)$ without the size restriction. It never failed beyond rounding, in floating point. For Theorem \ref{upper}, 400 random laws made from disjoint blocks, a common event and raised marginals satisfied the lattice condition and had the prescribed marginals, in exact arithmetic. Two overlapping blocks, neither of which contains the other, violate the condition if they are switched on independently with probabilities strictly between $0$ and $1$, as they should. For part (c) the mixture of layers was built in 300 random cases with five elements and enlarged switching probabilities, and it satisfied the lattice condition and the marginal bounds. For Theorem \ref{graph} the counting bound behind $(a\delta)^a$ was compared with the exact proportion in 300 graphs. These tests check single steps.

\emph{Formal verification in Lean.} The file \texttt{Positiva.lean} (Lean 4.27.0 with Mathlib) contains complete proofs of three statements. Theorem \texttt{cota} is the bound $8/\sqrt k$ for every $k\ge2$ and every law with the lattice condition. Theorem \texttt{sin\_constante} derives that no positive constant works. Theorem \texttt{asociada} says that for every law there is one associated law with the same marginals that keeps the fraction $1-1/e$ for all monotone nonnegative functions at once. The only axioms are propositional extensionality, classical choice and quotient soundness. Three altered copies were rejected. They weakened the lattice condition, replaced $8$ by $4$, and replaced $1-1/e$ by $1-1/e^2$. The constant $\alpha_n$ of Theorem~\ref{assoc} for each $n$ and its sharpness are written proofs only, and so are Theorem \ref{graph} and parts (b) and (c) of Theorem \ref{upper}.

The file \texttt{Raiz.lean} proves part (a) of Theorem \ref{upper}, for every $n\ge1$, every law with equal marginals and every monotone $f\ge0$. It uses the same axioms. Three altered copies were rejected. They dropped the factor $\sqrt n$, dropped the factor $1-Mp$, and reversed the lattice condition.

\section*{Code and data}
The Lean files and the program are in the repository \url{https://github.com/Jehu-Lara/association-lattice-condition}, in the folders \texttt{lean} and \texttt{check}.

\section*{Use of artificial intelligence}
The mathematics, the proofs, the programs, the Lean files and the text were generated by AI systems. OpenAI GPT-6.3 Astra produced Theorem~\ref{assoc} and part (c) of Theorem~\ref{upper}. Anthropic Claude Opus 5.6 produced Theorems~\ref{lat} and~\ref{graph}, parts (a) and (b) of Theorem~\ref{upper}, the Lean files and the text. Each system read the proofs of the other. Astra read version 5.1 and a draft of the present version and found no false theorem. The errors of detail that it found are corrected here, and it has not seen the last corrections. No person has checked the proofs line by line. Jehu Lara directed the project and is responsible for its release.

\end{document}